\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage{amsmath,amssymb,enumitem,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\lcm}{\mathrm{lcm}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ii}{\mathrm{i}}
\title[Divisibility and affine 6-designs]{Divisibility and affine 6-designs in large dimension}
\author{Hongxue Liang}
\address{(Hongxue Liang) School of Mathematics, Foshan University, Foshan, Guangdong 528000, China}
\email{hongxueliang@fosu.edu.cn}
\author{Binzhou Xia}
\address{(Binzhou Xia) School of Mathematics and Statistics, The University of Melbourne, Parkville, VIC 3010, Australia}
\email{binzhoux@unimelb.edu.au}
\author{Shenglin Zhou}
\address{(Shenglin Zhou) School of Mathematics, South China University of Technology, Guangzhou, Guangdong 510640, China}
\email{slzhou@scut.edu.cn}
\begin{document}
\begin{abstract}
Let $d\geq2^{18}$ and $7\leq k\leq2^d-7$. We prove that a noncomplete $6$-$(2^d,k,\lambda)$ design admitting a block-transitive subgroup of $\AGL_d(2)$ exists if and only if $2^d-3$ divides $\lcm(k,k-1,k-2,k-3)$ and $2^d-5$ divides $\lcm(k,k-1,\ldots,k-5)$. Whenever these conditions hold, the blocks can be chosen to form a single $\AGL_d(2)$-orbit. Thus the affine case of the Cameron--Praeger conjecture, in this dimension range, reduces to the nonexistence of solutions to two divisibility conditions.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A $t$-$(v,k,\lambda)$ design consists of a set of $v$ points and a collection of $k$-subsets, called blocks, such that every $t$-subset lies in exactly $\lambda$ blocks. Throughout this paper, designs are simple, meaning that blocks are not repeated, and $\lambda\geq1$. A design is \emph{noncomplete} if its blocks are not all the $k$-subsets, and \emph{block-transitive} if some automorphism group is transitive on its block set.

Cameron and Praeger~\cite{CP1993} conjectured that there is no noncomplete block-transitive $6$-design, and reduced the conjecture to two cases: the affine case, where the automorphism group is a subgroup of $\AGL_d(2)$ acting on $\mathbb{F}_2^d$, and the projective linear case. There has been recent progress on the conjecture for certain values of $\lambda$ (see~\cite{HLW,WGY}). In this paper we treat the affine case, with no restriction on $\lambda$, and show that the conjecture is then equivalent to a purely arithmetic statement.

\begin{theorem}\label{thm:main}
Let $d\geq2^{18}$ and $7\leq k\leq2^d-7$ be integers. The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{item:design} there is a noncomplete $6$-$(2^d,k,\lambda)$ design, for some $\lambda\geq1$, admitting a subgroup of $\AGL_d(2)$ transitive on its block set;
\item\label{item:arithmetic} $2^d-3$ divides $\lcm(k,k-1,k-2,k-3)$, and $2^d-5$ divides $\lcm(k,k-1,\ldots,k-5)$.
\end{enumerate}
If these conditions hold, then the blocks can be chosen to form one orbit of $\AGL_d(2)$ on the set of $k$-subsets of $\mathbb{F}_2^d$.
\end{theorem}

Thus, for $d\geq2^{18}$, the affine case of the conjecture is equivalent to the nonexistence of solutions to the two divisibility conditions with $7\leq k\leq2^d-7$.

\begin{remark}\label{rem:dimension}
The condition $d\geq2^{18}$ in Theorem~\ref{thm:main} can be removed, but the proof then becomes much longer. We impose this condition to keep the present paper short, and make no attempt to optimize it. The complete result, for all $d$, will be given in an extended version of this work.
\end{remark}

We do not know whether there are integers $d$ and $k$ satisfying Theorem~\ref{thm:main}\ref{item:arithmetic}. However, the necessity of this condition, which holds for all $d$, already leads to a strong restriction on $\lambda$. For example, we have the following proposition.

\begin{proposition}\label{prop:lambda}
Let $d\geq4$ and $7\leq k\leq2^d-7$ be integers. If there is a noncomplete $6$-$(2^d,k,\lambda)$ design admitting a subgroup of $\AGL_d(2)$ transitive on its block set, then $d\geq45$, and $\lambda$ is divisible by $2^{\lceil3d/20\rceil-3}$.
\end{proposition}

The rest of the paper is organized as follows. In Section~\ref{sec:config} we show that the orbit of a $k$-subset $B$ under $\AGL_d(2)$ forms a $6$-design if and only if three configuration counts of $B$ equal their averages over all $k$-subsets, and that the three averages are integers if and only if Theorem~\ref{thm:main}\ref{item:arithmetic} holds. This is used in Section~\ref{sec:lambda} to prove Proposition~\ref{prop:lambda}. For Theorem~\ref{thm:main}, it remains to find a $k$-subset attaining the three averages simultaneously. Following the approach to local limit theorems for subgraph counts in~\cite{Berkowitz,SS}, we express the proportion of such $k$-subsets as a Fourier integral in Section~\ref{sec:harmonic}, and estimate the integrand near the origin in Section~\ref{sec:central} and away from the origin in Section~\ref{sec:outer}. The proof of Theorem~\ref{thm:main} is completed in Section~\ref{sec:proof}.

\section{Configurations and divisibility}\label{sec:config}

Let $V=\mathbb{F}_2^d$ with $d\geq4$, let $v=|V|=2^d$, and let $G=\AGL_d(2)$. Note that four distinct points of $V$ form an affine plane if and only if their sum is zero. For integers $a\geq0$ and $n\geq1$, let $(a)_n=a(a-1)\cdots(a-n+1)$. For a subset $B$ of $V$, let $P(B)$, $Q(B)$ and $R(B)$ denote the numbers of affine planes contained in $B$, of $6$-subsets of $B$ spanning an affine $3$-space, and of $6$-subsets of $B$ whose elements have sum zero, respectively. Then
\[
P(V)=\frac{(v)_3}{24},\quad Q(V)=\frac{(v)_3(v-4)}{48},\quad R(V)=\frac{(v)_3(v-4)(v-8)}{720}.
\]
To verify the last equality, note that in a $6$-subset whose elements have sum zero, each point is the sum of the other five, and that five distinct points extend to such a $6$-subset if and only if no four of them have sum zero. We therefore count ordered $5$-tuples $(x_1,\ldots,x_5)$ of distinct points with this property. There are $(v)_3$ choices for $(x_1,x_2,x_3)$. The point $x_4$ must avoid $x_1,x_2,x_3$ and $x_1+x_2+x_3$, and then $x_5$ must avoid the eight distinct points consisting of $x_1,x_2,x_3,x_4$ and the sums of three of them. Since each $6$-subset arises from $6!$ such $5$-tuples, the formula for $R(V)$ follows.

Let $6\leq k\leq v-6$, and choose $B$ uniformly at random from all $k$-subsets of $V$. A fixed $h$-subset of $V$ with $h\leq k$ is contained in $B$ with probability $\binom{k}{h}/\binom{v}{h}$. Hence the expectations of $P(B)$, $Q(B)$ and $R(B)$ are
\[
\mu_P=P(V)\frac{\binom{k}{4}}{\binom{v}{4}}=\frac{\binom{k}{4}}{v-3},\ \ \mu_Q=Q(V)\frac{\binom{k}{6}}{\binom{v}{6}}=\frac{15\binom{k}{6}}{(v-3)(v-5)},\ \ \mu_R=R(V)\frac{\binom{k}{6}}{\binom{v}{6}}=\frac{(v-8)\binom{k}{6}}{(v-3)(v-5)},
\]
respectively. For integers $a\geq n\geq1$, let $L_n(a)=\lcm(a,a-1,\ldots,a-n+1)$.

\begin{lemma}\label{lem:integrality}
Let $6\leq k\leq v-6$. Then $\mu_P$, $\mu_Q$ and $\mu_R$ are all integers if and only if $v-3$ divides $L_4(k)$ and $v-5$ divides $L_6(k)$. Moreover, each of these two divisibility conditions holds for $k$ if and only if it holds for $v-k$.
\end{lemma}

\begin{proof}
Since $\gcd(v-3,24)=1$, the number $\mu_P=(k)_4/(24(v-3))$ is an integer if and only if $v-3$ divides $(k)_4$. Each prime divisor of $v-3$ is at least $5$, so it divides at most one of $k,k-1,k-2,k-3$. Hence $v-3$ divides $(k)_4$ if and only if $v-3$ divides $L_4(k)$.

Now suppose that $\mu_P$ is an integer. Since
\[
\frac{(k)_6}{48}=\frac{(k)_4}{24}\binom{k-4}{2}=(v-3)\mu_P\binom{k-4}{2},
\]
we see that $v-3$ divides $(k)_6/48$. As $\gcd(v-3,v-5)=1$, it follows that $\mu_Q=(k)_6/(48(v-3)(v-5))$ is an integer if and only if $v-5$ divides $(k)_6/48$. Let $p$ be a prime divisor of $v-5$. Since $\gcd(v-5,10)=1$, either $p\geq7$ or $p=3$. If $p\geq7$, then $p$ divides at most one of $k,k-1,\ldots,k-5$, and so $(k)_6/48$ and $L_6(k)$ have the same exponent of $p$. If $p=3$, then exactly two of $k,k-1,\ldots,k-5$ are divisible by $3$, and at least one of these two is not divisible by $9$. Thus the exponent of $3$ in $(k)_6$ exceeds that in $L_6(k)$ by exactly $1$, and again $(k)_6/48$ and $L_6(k)$ have the same exponent of $p$. Hence $v-5$ divides $(k)_6/48$ if and only if $v-5$ divides $L_6(k)$.

Suppose further that $\mu_Q$ is an integer. From $(v-3)(v-5)\mu_Q=15\binom{k}{6}$ we obtain
\[
v(v-8)\mu_Q=\bigl((v-3)(v-5)-15\bigr)\mu_Q=15\left(\binom{k}{6}-\mu_Q\right).
\]
Since $\gcd(15,v)=1$, it follows that $15$ divides $(v-8)\mu_Q$, and so $\mu_R=(v-8)\mu_Q/15$ is an integer.

Finally, $v-k-i=(v-3)-(k-(3-i))$ for $i\in\{0,1,2,3\}$. Hence a prime power dividing $v-3$ divides one of $v-k,\ldots,v-k-3$ if and only if it divides one of $k,\ldots,k-3$. This shows that $v-3$ divides $L_4(v-k)$ if and only if $v-3$ divides $L_4(k)$. Similarly, $v-5$ divides $L_6(v-k)$ if and only if $v-5$ divides $L_6(k)$.
\end{proof}

The divisibility conditions also give a lower bound for $k$.

\begin{lemma}\label{lem:arith}
Let $d\geq45$ and $7\leq k\leq v-7$. If $v-3$ divides $L_4(k)$ and $v-5$ divides $L_6(k)$, then $k>v^{3/8}$.
\end{lemma}

\begin{proof}
Let $M=(k)_4\bigl((k)_4-(v-3)(48k-180)\bigr)$. Since $v-3$ divides $(k)_4$, we see that $(v-3)^2$ divides $M$. A direct calculation shows that
\[
M=(k)_6(k^2+3k+18)-(v-5)(k)_4(48k-180).
\]
As $v-5$ divides $(k)_6$, it follows that $v-5$ divides $M$. Since $8$ divides $(k)_4$ and $(v-3)(48k-180)$ is congruent to $4$ modulo $8$, so is the second factor of $M$. Thus $M\neq0$, and $32$ divides $M$. Since $v-3$ and $v-5$ are coprime odd integers, we conclude that $32(v-3)^2(v-5)$ divides $M$, and so
\[
|M|\geq32(v-3)^2(v-5)>v^3.
\]
On the other hand, since both $(k)_4$ and $(v-3)(48k-180)$ are positive, we have $|M|\leq\max(k^8,48vk^5)$. If $k\leq v^{3/8}$, then $k^8\leq v^3$ and $48vk^5\leq48v^{23/8}\leq v^3$, as $v^{1/8}\geq2^{45/8}>48$. This is a contradiction.
\end{proof}

For a $k$-subset $B$ of $V$ and a subgroup $K$ of $G$, write $B^K$ for the orbit of $B$ under the induced action of $K$ on the set of $k$-subsets of $V$.

\begin{lemma}\label{lem:config}
Let $6\leq k\leq v-6$, and let $B$ be a $k$-subset of $V$. Then $(V,B^G)$ is a $6$-design if and only if $(P(B),Q(B),R(B))=(\mu_P,\mu_Q,\mu_R)$. Moreover, if $(V,B^K)$ is a $6$-design for some subgroup $K$ of $G$, then $(P(B),Q(B),R(B))=(\mu_P,\mu_Q,\mu_R)$.
\end{lemma}

\begin{proof}
We first determine the $G$-orbits on the set of $6$-subsets of $V$. For a $6$-subset $S=\{x_1,\ldots,x_6\}$ of $V$, let
\[
\mathcal{C}(S)=\biggl\{(a_1,\ldots,a_6)\in\mathbb{F}_2^6\,\biggm|\,\sum_{i=1}^6a_i=0,\ \sum_{i=1}^6a_ix_i=0\biggr\}.
\]
Since $x_1,\ldots,x_6$ are distinct, every nonzero element of $\mathcal{C}(S)$ has exactly four or six nonzero coordinates. The elements with exactly four nonzero coordinates correspond to the affine planes contained in $S$, and $(1,1,1,1,1,1)\in\mathcal{C}(S)$ if and only if the points of $S$ have sum zero. The affine span of $S$ has dimension $5-\dim(\mathcal{C}(S))$. As $|S|>4$, this dimension is at least $3$, and so $\dim(\mathcal{C}(S))\leq2$. Suppose that $\dim(\mathcal{C}(S))=2$. If $(1,1,1,1,1,1)\in\mathcal{C}(S)$, then its sum with another nonzero element of $\mathcal{C}(S)$ has at most two nonzero coordinates, a contradiction. Hence each of the three nonzero elements of $\mathcal{C}(S)$ has exactly two zero coordinates. Since the sum of any two of them is the third, no two of them have a zero coordinate in common. Therefore, for a suitable labeling of the points of $S$, one of the types in Table~\ref{tab:types} occurs.

\begin{table}[!htb]
\centering
\caption{Types of $6$-subsets of $V$}\label{tab:types}
\begin{tabular}{c|c|c|c}
\hline
Type & $\mathcal{C}(S)$ & Dimension of the affine span of $S$ & $P(S)$\\
\hline
$(1)$ & $0$ & $5$ & $0$\\
$(2)$ & $\langle(1,1,1,1,0,0)\rangle$ & $4$ & $1$\\
$(3)$ & $\langle(1,1,1,1,1,1)\rangle$ & $4$ & $0$\\
$(4)$ & $\langle(1,1,1,1,0,0),(1,1,0,0,1,1)\rangle$ & $3$ & $3$\\
\hline
\end{tabular}
\end{table}

The group $G$ preserves affine relations, and so it preserves each type. Conversely, two $6$-subsets of the same type can be labeled as $\{x_1,\ldots,x_6\}$ and $\{y_1,\ldots,y_6\}$ with the same affine relations. Then there is an affine isomorphism between their affine spans mapping $x_i$ to $y_i$ for all $i\in\{1,\ldots,6\}$, and this isomorphism extends to an element of $G$. Thus the nonempty types are precisely the $G$-orbits on the set of $6$-subsets of $V$.

For $i\in\{1,2,3,4\}$, let $N_i(B)$ and $N_i(V)$ denote the numbers of $6$-subsets of type~$(i)$ contained in $B$ and in $V$, respectively. We show that $(V,B^G)$ is a $6$-design if and only if
\begin{equation}\label{eq:proportion}
\frac{N_i(B)}{\binom{k}{6}}=\frac{N_i(V)}{\binom{v}{6}}\quad\text{for all }i\in\{1,2,3,4\},
\end{equation}
and that~\eqref{eq:proportion} holds whenever $(V,B^K)$ is a $6$-design for some subgroup $K$ of $G$. First suppose that $(V,B^K)$ is a $6$-$(v,k,\lambda)$ design. Counting the pairs of a $6$-subset and a block containing it gives $|B^K|\binom{k}{6}=\lambda\binom{v}{6}$. Since $K$ preserves each type, every block contains exactly $N_i(B)$ subsets of type~$(i)$, and so $|B^K|N_i(B)=\lambda N_i(V)$. These two equalities give~\eqref{eq:proportion}. Conversely, suppose that~\eqref{eq:proportion} holds. For each $i$ with $N_i(V)>0$, the $6$-subsets of type~$(i)$ form a single $G$-orbit, and hence each of them lies in the same number of blocks in $B^G$. By~\eqref{eq:proportion}, this number is
\[
\frac{|B^G|N_i(B)}{N_i(V)}=\frac{|B^G|\binom{k}{6}}{\binom{v}{6}},
\]
which is positive and independent of $i$. Therefore, $(V,B^G)$ is a $6$-design.

It remains to express~\eqref{eq:proportion} in terms of $P(B)$, $Q(B)$ and $R(B)$. By Table~\ref{tab:types}, we have $N_3=R$ and $N_4=Q$ on both $B$ and $V$, and so the equalities in~\eqref{eq:proportion} for $i=3$ and $i=4$ are $R(B)=\mu_R$ and $Q(B)=\mu_Q$, respectively. Counting the pairs $(A,S)$ of an affine plane $A$ and a $6$-subset $S$ with $A\subseteq S\subseteq B$, and likewise with $A\subseteq S\subseteq V$, we obtain
\[
N_2(B)+3N_4(B)=\binom{k-4}{2}P(B)\quad\text{and}\quad N_2(V)+3N_4(V)=\binom{v-4}{2}P(V).
\]
Since $\binom{k}{4}\binom{k-4}{2}=15\binom{k}{6}$ and $\binom{v}{4}\binom{v-4}{2}=15\binom{v}{6}$, it follows that, given the equality for $i=4$, the equality for $i=2$ is equivalent to $P(B)=P(V)\binom{k}{4}/\binom{v}{4}=\mu_P$. Finally, the equality for $i=1$ follows from the other three, as the four types partition the sets of $6$-subsets of $B$ and of $V$. This completes the proof.
\end{proof}

It is well known that the complements of the blocks of a noncomplete $6$-design with $v$ points and block size at most $v-6$ form a noncomplete $6$-design. Since $(V\setminus B)^g=V\setminus B^g$ for all $B\subseteq V$ and $g\in G$, it follows that, for a $k$-subset $B$ of $V$ with $6\leq k\leq v-6$,
\begin{equation}\label{eq:complement}
\text{if $(V,B^G)$ is a noncomplete $6$-design, then so is $(V,(V\setminus B)^G)$.}
\end{equation}

\section{Divisibility of $\lambda$}\label{sec:lambda}

In this section we prove Proposition~\ref{prop:lambda}. As in~\cite{WGY}, we consider the action of a $2$-group on the set of blocks containing a given $6$-subset.

\begin{proof}[\rm\textbf{Proof of Proposition~\ref{prop:lambda}}]
Suppose that there is such a design, and let $K$ be a subgroup of $G$ transitive on its block set. By Lemmas~\ref{lem:config} and~\ref{lem:integrality}, $v-3$ divides $L_4(k)$ and $v-5$ divides $L_6(k)$, and the same holds with $v-k$ in place of $k$. A direct calculation shows that this is impossible for $d\leq44$. Hence $d\geq45$, and both $k$ and $v-k$ are greater than $v^{3/8}$ by Lemma~\ref{lem:arith}. Since $K$ is transitive on the block set of a $6$-design, it is $3$-homogeneous on $V$ by~\cite[Theorem~2.1]{CP1993}. As $K\leq G$ and $d\geq45$, the classification of finite $3$-homogeneous groups (see~\cite{CK1979,Kantor1972}) implies that $K=G$.

Let $2^a$ be the largest power of $2$ dividing $\lambda$. Let $e_1,\ldots,e_d$ be a basis of $V$, let $V_i=\langle e_1,\ldots,e_i\rangle$ for $i\in\{0,1,\ldots,d\}$, and let $U$ be the group of linear transformations $g$ of $V$ such that $g$ fixes $V_3$ pointwise and $e_i^g\in e_i+V_{i-1}$ for all $i\in\{4,\ldots,d\}$. Then $U$ is a $2$-subgroup of $G$. Take a $6$-subset $S$ of $V_3$. Since $U$ fixes $S$ pointwise, it acts on the set of blocks containing $S$. This set has size $\lambda$, which is not divisible by $2^{a+1}$. Hence some $U$-orbit on this set has length at most $2^a$. Let $B$ be a block in such an orbit, and let $U_B$ be the setwise stabilizer of $B$ in $U$, so that $|U:U_B|\leq2^a$.

Let $C$ be one of $B$ and $V\setminus B$ such that $|C|=\min(k,v-k)$, and let $m=|C|$. Then $m>v^{3/8}>8$, and $U_B$ stabilizes $C$. Let $j$ be the least integer such that $C\subseteq V_j$. Then $j\geq4$, and we may take $x\in C\setminus V_{j-1}$. For $w\in V_{j-1}$, let $g_w$ be the element of $U$ that maps $e_j$ to $e_j+w$ and fixes $e_i$ for all $i\neq j$. Then $\{g_w\mid w\in V_{j-1}\}$ is a subgroup of $U$ isomorphic to $V_{j-1}$, and so its intersection with $U_B$ is $\{g_w\mid w\in W\}$ for some subspace $W$ of $V_{j-1}$ with
\begin{equation}\label{eq:W}
|W|\geq\frac{|V_{j-1}|}{2^a}=\frac{|V_j|}{2^{a+1}}\geq\frac{m}{2^{a+1}}.
\end{equation}
Since $x^{g_w}=x+w$ for every $w\in W$, we conclude that $x+W\subseteq C$.

Let $y\cdot z$ denote the standard inner product of $y,z\in V$, and let $W^\perp=\{y\in V\mid y\cdot w=0\text{ for all }w\in W\}$. For $X\subseteq V$ and $y\in V$, let $c_X(y)=\sum_{z\in X}(-1)^{y\cdot z}$. Then $v^{-1}\sum_{y\in V}c_X(y)^6$ is the number of $6$-tuples in $X^6$ with sum zero. Considering which points occur an odd number of times in such a tuple, we obtain
\[
\frac{1}{v}\sum_{y\in V}c_X(y)^6=720R(X)+(360|X|-960)P(X)+15|X|^3-30|X|^2+16|X|.
\]
By~\eqref{eq:complement}, $(V,C^G)$ is a $6$-design, and so Lemma~\ref{lem:config} implies that $P(C)$ and $R(C)$ are equal to the averages of $P(X)$ and $R(X)$ over all $m$-subsets $X$ of $V$. Therefore, $\sum_{y\in V}c_C(y)^6$ is equal to the average of $\sum_{y\in V}c_X(y)^6$ over all $m$-subsets $X$. Since $c_X(0)=m$ for every such $X$, the same is true for the sums over $y\in V\setminus\{0\}$. For each $y\in V\setminus\{0\}$, the average of $c_X(y)^6$ over all $m$-subsets $X$ is at most the sixth moment of the sum of $m$ independent random variables taking the values $1$ and $-1$ with probability $1/2$ each, by~\cite[Theorem~4]{Hoeffding1963}. This sixth moment is $15m^3-30m^2+16m$. Thus
\begin{equation}\label{eq:sixth}
\sum_{y\in V\setminus\{0\}}c_C(y)^6\leq15vm^3.
\end{equation}

On the other hand, since $x+W\subseteq C$, we have
\[
\sum_{y\in W^\perp}(-1)^{x\cdot y}c_C(y)=\sum_{z\in C}\,\sum_{y\in W^\perp}(-1)^{(x+z)\cdot y}=|W^\perp|\,|C\cap(x+W)|=|W^\perp|\,|W|=v.
\]
As $c_C(0)=m\leq v/2$, it follows that $\sum_{y\in W^\perp\setminus\{0\}}|c_C(y)|\geq v/2$. By H\"{o}lder's inequality and~\eqref{eq:sixth}, this implies that
\[
\left(\frac{v}{2}\right)^6\leq|W^\perp|^5\sum_{y\in V\setminus\{0\}}c_C(y)^6\leq\left(\frac{v}{|W|}\right)^5\cdot15vm^3,
\]
and so $|W|^5\leq960m^3$. Combining this with~\eqref{eq:W}, we obtain $m^2\leq960\cdot2^{5(a+1)}<2^{5a+15}$. Since $m>v^{3/8}=2^{3d/8}$, we conclude that $a>3d/20-3$, and hence $a\geq\lceil3d/20\rceil-3$.
\end{proof}

\section{Harmonic functions and Fourier inversion}\label{sec:harmonic}

For the rest of the paper, let $d\geq2^{18}$ and $v^{3/8}\leq k\leq v/2$, and let
\[
\rho=\frac{k}{v},\quad s=\rho(1-\rho),\quad \tau=v^{\frac{1}{160}}.
\]
Then $\rho\geq v^{-5/8}$ and $\rho/2\leq s\leq\rho$. Moreover, $\tau>2^{1600}$, so that $\tau$ exceeds all the numerical constants below.

For $h\in\{1,\ldots,6\}$, a real-valued function $a$ on the set of $h$-subsets of $V$ is said to be \emph{harmonic} if $\sum_{A\supseteq T}a(A)=0$ for every $(h-1)$-subset $T$ of $V$, where $A$ runs over the $h$-subsets. If $a$ is harmonic, then summing these equalities over the $(h-1)$-subsets containing a given set gives
\begin{equation}\label{eq:harmonic}
\sum_{A\supseteq T}a(A)=0\quad\text{for every }T\subseteq V\text{ with }|T|<h.
\end{equation}
For $w=(w_x)_{x\in V}\in\mathbb{R}^V$ and $A\subseteq V$, let $w_A=\prod_{x\in A}w_x$, and let $f_a(w)=\sum_Aa(A)w_A$. We identify a subset of $V$ with its characteristic vector, so that $f_a(B)=\sum_{A\subseteq B}a(A)$ for $B\subseteq V$. Let $\mathbf{1}\in\mathbb{R}^V$ be the all-one vector. If $a$ is harmonic, then
\begin{equation}\label{eq:shift}
f_a(w+y\mathbf{1})=f_a(w)\quad\text{for all }w\in\mathbb{R}^V\text{ and }y\in\mathbb{R},
\end{equation}
since the coefficient of $y^{h-|T|}w_T$ on the left-hand side is the sum in~\eqref{eq:harmonic} when $|T|<h$. In particular, $f_a(V\setminus B)=f_a(\mathbf{1}-B)=(-1)^hf_a(B)$ for every $B\subseteq V$.

We use two kinds of random subsets of $V$. Let $\xi=(\xi_x)_{x\in V}$, where the $\xi_x$ are independent random variables taking the values $1$ and $0$ with probabilities $\rho$ and $1-\rho$. We regard $\xi$ as a random subset of $V$. Let $z_x=\xi_x-\rho$ and $z=(z_x)_{x\in V}$. Then $|z_x|\leq1$, $\E(z_x)=0$ and $\E(z_x^2)=s$, and $f_a(\xi)=f_a(z)$ for every harmonic function $a$ by~\eqref{eq:shift}. Independently of $\xi$, order the points of $V$ uniformly at random, and for $j\in\{0,1,\ldots,v\}$, let $B_j$ be the set of the first $j$ points. Thus $B_k$ is a uniformly random $k$-subset of $V$. For functions $a$ and $a'$ on the set of $h$-subsets of $V$, let $\langle a,a'\rangle=\sum_Aa(A)a'(A)$ and $\|a\|^2=\langle a,a\rangle$.

\begin{lemma}\label{lem:covariance}
Let $a$ and $a'$ be harmonic functions on the sets of $h$-subsets and $h'$-subsets of $V$, respectively, where $h,h'\in\{1,\ldots,6\}$, and let $0\leq i\leq j\leq v$. If $h=h'$, then
\[
\E\bigl(f_a(B_i)f_{a'}(B_j)\bigr)=\frac{(i)_h(v-j)_h}{(v)_{2h}}\langle a,a'\rangle\quad\text{and}\quad\E\bigl(f_a(\xi)f_{a'}(\xi)\bigr)=s^h\langle a,a'\rangle.
\]
If $h\neq h'$, then both expectations are zero.
\end{lemma}

\begin{proof}
The statement for $\xi$ holds because $f_a(\xi)=f_a(z)$, $f_{a'}(\xi)=f_{a'}(z)$, and $\E(z_Az_{A'})$ is $s^{|A|}$ if $A=A'$ and zero otherwise. For the other statement, we have $f_{a'}(B_j)=(-1)^{h'}f_{a'}(V\setminus B_j)$. An $h$-subset $A$ and an $h'$-subset $A'$ with $A\subseteq B_i$ and $A'\subseteq V\setminus B_j$ are disjoint, and for given disjoint $A$ and $A'$ these inclusions hold with probability $p=(i)_h(v-j)_{h'}/(v)_{h+h'}$. Hence
\[
\E\bigl(f_a(B_i)f_{a'}(B_j)\bigr)=(-1)^{h'}p\sum_Aa(A)f_{a'}(V\setminus A)=p\sum_Aa(A)f_{a'}(A)=p\sum_{A'}a'(A')\sum_{A\supseteq A'}a(A).
\]
If $h<h'$, then the inner sum on the right-hand side is empty. If $h>h'$, then it is zero by~\eqref{eq:harmonic}. If $h=h'$, then it equals $a(A')$, and the right-hand side is $p\langle a,a'\rangle$.
\end{proof}

We now introduce the harmonic functions corresponding to $P$, $Q$ and $R$. For $J\in\{P,Q,R\}$, let $h_J$, $\beta_J$ and $e_J(t)$ with $t\in\{0,1,\ldots,h_J\}$ be given by the following table:
\[
\begin{array}{c|c|c|c}
J & h_J & \beta_J & e_J(0),e_J(1),\ldots,e_J(h_J)\\
\hline
P & 4 & 3 & 0,0,1,2,3\\
Q & 6 & 4 & 0,0,1,1,2,3,4\\
R & 6 & 5 & 0,0,1,2,3,4,5
\end{array}
\]
We say that an $h_J$-subset $A$ of $V$ has \emph{type $J$} if $J(A)=1$. Thus types $Q$ and $R$ are types~$(4)$ and~$(3)$ in Table~\ref{tab:types}, respectively. It is readily verified that
\begin{align}
&e_J(t)\leq\frac{\beta_Jt}{h_J}\quad\text{for all }t\in\{0,\ldots,h_J\},\label{eq:slope}\\
&e_J(t)\leq\frac{(\beta_J-1)t}{h_J-1}\quad\text{for all }t\in\{0,\ldots,h_J-1\},\label{eq:slope-proper}\\
&2^{-10}v^{\beta_J}\leq J(V)\leq\frac{v^{\beta_J}}{24}.\label{eq:total}
\end{align}
For $4$-subsets $A$ and $6$-subsets $S$ of $V$, let
\begin{align*}
a_P(A)&=P(A)-\frac{1}{v-3},\\
a_Q(S)&=Q(S)-\frac{3P(S)}{v-9}+\frac{30}{(v-5)(v-9)},\\
a_R(S)&=R(S)+\frac{P(S)}{v-9}-\frac{v+1}{(v-5)(v-9)}.
\end{align*}

\begin{lemma}\label{lem:functions}
The functions $a_P$, $a_Q$ and $a_R$ are harmonic, and the following statements hold:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{item:norm} For every $J\in\{P,Q,R\}$, we have $J(V)/2\leq\|a_J\|^2\leq J(V)$. Moreover, $0\leq\langle a_Q,a_R\rangle\leq3Q(V)/v$.
\item\label{item:completion} Let $J\in\{P,Q,R\}$. Then $|a_J(A)|\leq1$ for every $h_J$-subset $A$ of $V$, and $\sum_{A\supseteq T}|a_J(A)|\leq16v^{e_J(t)}$ for every $(h_J-t)$-subset $T$ of $V$ with $t\in\{0,\ldots,h_J\}$.
\item\label{item:four} For every $4$-subset $T$ of $V$, we have $\sum_{S\supseteq T}|a_Q(S)|\leq3vP(T)+44$ and $\sum_{S\supseteq T}|a_R(S)|\leq2v$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every $3$-subset of $V$ lies in exactly one affine plane, and so $a_P$ is harmonic. Let $T$ be a $5$-subset of $V$, and consider the $v-5$ subsets $S\supseteq T$ of size $6$. If $T$ contains an affine plane, then it contains exactly one, the affine span of $T$ has dimension $3$, and adding any of the other three points in this span to $T$ gives a subset of type $Q$. In this case, the sum of the points in $T$ lies in $T$, and hence no $S$ has type $R$. If $T$ contains no affine plane, then $T$ is affinely independent, no $S$ has type $Q$, and exactly one $S$ has type $R$. Thus $\sum_SQ(S)=3P(T)$ and $\sum_SR(S)=1-P(T)$. Of the ten $3$-subsets of $T$, exactly $4P(T)$ lie in an affine plane contained in $T$, and each of the others lies in an affine plane contained in exactly one $S$. Hence $\sum_SP(S)=(v-5)P(T)+10-4P(T)=(v-9)P(T)+10$. Substituting these sums into the definitions, we conclude that $a_Q$ and $a_R$ are harmonic.

By~\eqref{eq:harmonic} with $T=\varnothing$, the functions $a_P$, $a_Q$ and $a_R$ are orthogonal to the constant functions. Moreover, $a_Q$ and $a_R$ are orthogonal to $P$, because $\sum_SP(S)a_J(S)=\sum_A\sum_{S\supseteq A}a_J(S)=0$ for $J\in\{Q,R\}$, where $A$ runs over the affine planes. Hence $\|a_J\|^2=\sum_AJ(A)a_J(A)$ for $J\in\{P,Q,R\}$, and $\langle a_Q,a_R\rangle=\sum_SQ(S)a_R(S)$. A subset of type $Q$ contains exactly three affine planes, and a subset of type $R$ contains none. Therefore, on subsets of types $P$, $Q$ and $R$, respectively, $a_P$, $a_Q$ and $a_R$ take the values
\[
1-\frac{1}{v-3},\quad1-\frac{9}{v-9}+\frac{30}{(v-5)(v-9)},\quad1-\frac{v+1}{(v-5)(v-9)},
\]
all of which lie in the interval $[1/2,1]$. On subsets of type $Q$, the function $a_R$ takes the value
\[
\frac{3}{v-9}-\frac{v+1}{(v-5)(v-9)}=\frac{2(v-8)}{(v-5)(v-9)}\leq\frac{3}{v}.
\]
This proves~\ref{item:norm}.

The above values also show that $|a_J(A)|\leq1$ if $A$ has type $J$. If $A$ is not of type $J$, then $|a_J(A)|\leq1$ as $P(A)\leq3$. This proves~\ref{item:completion} for $t=0$. Let $t\geq1$, and let $T$ be an $(h_J-t)$-subset. By~\eqref{eq:harmonic}, the sum $\sum_{A\supseteq T}|a_J(A)|$ is twice the sum of the positive terms of $\sum_{A\supseteq T}a_J(A)$, and is also twice the sum of the absolute values of its negative terms. For $J\in\{P,R\}$, we have $a_J(A)\geq-2/v$ for every $A$, and so
\[
\sum_{A\supseteq T}|a_J(A)|\leq\frac{4}{v}\binom{v-h_J+t}{t}\leq\frac{4v^{t-1}}{t!}.
\]
Since $e_J(t)=t-1$, this proves~\ref{item:completion} for $J\in\{P,R\}$ and the second inequality in~\ref{item:four}. Now let $J=Q$. Then $a_Q(S)\leq Q(S)+32/v^2$ for every $6$-subset $S$. For $t=1$, at most three subsets $S\supseteq T$ have type $Q$, and so $\sum_{S\supseteq T}|a_Q(S)|\leq2(3+32/v)<16$. For $t=2$, the number of subsets $S\supseteq T$ of type $Q$ is $6(v-4)/4$ if $T$ is an affine plane, as $T$ lies in $(v-4)/4$ affine $3$-spaces, and is $6$ otherwise. Hence
\[
\sum_{S\supseteq T}|a_Q(S)|\leq2\left(\frac{3(v-4)}{2}P(T)+6+\frac{32}{v^2}\binom{v-4}{2}\right)\leq3vP(T)+44,
\]
which proves~\ref{item:four} and the case $t=2$ of~\ref{item:completion}. For $t=3$, summing this bound over the $4$-subsets containing $T$, exactly one of which is an affine plane, we count each $S$ three times, and so $\sum_{S\supseteq T}|a_Q(S)|\leq(3v+44v)/3<16v$. For $t\geq4$, there are at most $v^{t-3}$ subsets of size $3$ containing $T$, and every $S\supseteq T$ contains one of them. Hence $\sum_{S\supseteq T}|a_Q(S)|\leq16v\cdot v^{t-3}=16v^{e_Q(t)}$.
\end{proof}

Let $c=\binom{k-4}{2}/(v-9)$. For every $k$-subset $B$ of $V$, we have
\begin{align}
&f_{a_P}(B)=P(B)-\mu_P,\label{eq:fP}\\
&f_{a_Q}(B)=Q(B)-\mu_Q-3c(P(B)-\mu_P),\label{eq:fQ}\\
&f_{a_R}(B)=R(B)-\mu_R+c(P(B)-\mu_P).\label{eq:fR}
\end{align}
In fact, each affine plane in $B$ lies in exactly $\binom{k-4}{2}$ of the $6$-subsets of $B$, and so the two sides of each equality differ by a constant depending only on $v$ and $k$. This constant is zero because both sides have mean zero over the $k$-subsets $B$, where the left-hand sides have mean zero by~\eqref{eq:harmonic} with $T=\varnothing$.

For $J\in\{P,Q,R\}$, let $\sigma_J=s^{h_J/2}\|a_J\|$ and $F_J=f_{a_J}/\sigma_J$, and let $F=(F_P,F_Q,F_R)$. Then $\E(F_J(\xi)^2)=1$ by Lemma~\ref{lem:covariance}. It follows from Lemma~\ref{lem:functions}\ref{item:norm}, \eqref{eq:total} and $\rho/2\leq s\leq\rho$ that
\begin{equation}\label{eq:sigma}
2^{-18}\rho^{h_J}v^{\beta_J}\leq\sigma_J^2\leq s^{h_J}J(V).
\end{equation}
As $\rho\geq v^{-5/8}$ and $\beta_J-5h_J/8\geq1/4$, we have $\sigma_J^2\geq2^{-18}v^{1/4}$, and so $\sigma_J>\tau^{19}$.

For $u=(u_P,u_Q,u_R)\in\mathbb{R}^3$, let $\Phi(u)=\E(e^{\ii u\cdot F(B_k)})$, where $u\cdot F(B_k)$ is the standard inner product, and let $\|u\|$ be the Euclidean norm of $u$. Let
\[
\mathcal{L}=\prod_{J\in\{P,Q,R\}}[-\pi\sigma_J,\pi\sigma_J]\quad\text{and}\quad\mathcal{U}=[-\tau^4,\tau^4]\times[-\tau,\tau]\times[-\tau,\tau].
\]
Then $\mathcal{U}\subseteq\mathcal{L}$. By~\eqref{eq:sigma} and~\eqref{eq:total}, the volume of $\mathcal{L}$ is at most $(2\pi)^3s^8v^6/24^{3/2}<v^6$.

\begin{lemma}\label{lem:inversion}
If $\mu_P$, $\mu_Q$ and $\mu_R$ are integers, then
\[
\Prob\bigl((P(B_k),Q(B_k),R(B_k))=(\mu_P,\mu_Q,\mu_R)\bigr)=\frac{1}{(2\pi)^3\sigma_P\sigma_Q\sigma_R}\int_{\mathcal{L}}\Phi(u)\,du.
\]
\end{lemma}

\begin{proof}
Let $B$ be a $k$-subset of $V$. We claim that
\[
\frac{1}{(2\pi)^3}\int_{[-\pi,\pi]^3}e^{\ii(\theta_Pf_{a_P}(B)+\theta_Qf_{a_Q}(B)+\theta_Rf_{a_R}(B))}\,d\theta
\]
is $1$ if $(P(B),Q(B),R(B))=(\mu_P,\mu_Q,\mu_R)$, and is $0$ otherwise. By~\eqref{eq:fP}, $f_{a_P}(B)=P(B)-\mu_P$ is an integer, and so integrating with respect to $\theta_P$ gives $0$ unless $P(B)=\mu_P$. If $P(B)=\mu_P$, then by~\eqref{eq:fQ} and~\eqref{eq:fR}, both $f_{a_Q}(B)=Q(B)-\mu_Q$ and $f_{a_R}(B)=R(B)-\mu_R$ are integers, and the claim follows. Now take the average over all $k$-subsets $B$, and substitute $u_J=\sigma_J\theta_J$ for $J\in\{P,Q,R\}$.
\end{proof}

\section{The integrand near the origin}\label{sec:central}

In this section we show that $\Phi(u)$ is close to $e^{-\|u\|^2/2}$ for $u\in\mathcal{U}$. We first replace $B_k$ by $\xi$.

\begin{lemma}\label{lem:replacement}
For every $u\in\mathbb{R}^3$, we have $\bigl|\Phi(u)-\E(e^{\ii u\cdot F(\xi)})\bigr|\leq7\|u\|k^{-1/4}$.
\end{lemma}

\begin{proof}
Since $\xi$ is independent of the ordering of $V$, the random subset $B_{|\xi|}$ has the same distribution as $\xi$. Let $J\in\{P,Q,R\}$, let $h=h_J$, and let $r=\E(F_J(B_k)^2)$. By Lemma~\ref{lem:covariance}, for each $j\in\{0,1,\ldots,v\}$, the ratio of $\E(F_J(B_j)F_J(B_k))$ to $r$ is $(j)_h/(k)_h$ if $j\leq k$, and is $(v-j)_h/(v-k)_h$ if $j\geq k$. If $j\leq k$, then this ratio is the probability that a random $h$-subset of $\{1,\ldots,k\}$ is contained in $\{1,\ldots,j\}$, which is at least $1-h(k-j)/k$. Similarly, if $j\geq k$, then the ratio is at least $1-h(j-k)/(v-k)$. As $h\leq6$ and $v-k\geq k$, the ratio is at least $1-6|j-k|/k$ in both cases. Since $|\xi|$ has mean $k$ and variance $vs\leq k$, we have $\E\bigl||\xi|-k\bigr|\leq\sqrt{k}$, and hence
\[
\E\bigl(F_J(B_{|\xi|})F_J(B_k)\bigr)\geq\left(1-\frac{6}{\sqrt{k}}\right)r.
\]
Also, $(v)_{2h}s^h\leq k^h(v-k)^h$, and so Lemma~\ref{lem:covariance} gives
\[
r=\frac{(k)_h(v-k)_h}{(v)_{2h}s^h}\geq\prod_{i=0}^{h-1}\left(1-\frac{i}{k}\right)\left(1-\frac{i}{v-k}\right)\geq1-\frac{30}{k}.
\]
Since $\E(F_J(B_{|\xi|})^2)=\E(F_J(\xi)^2)=1$, it follows that
\[
\E\Bigl(\bigl(F_J(B_{|\xi|})-F_J(B_k)\bigr)^2\Bigr)\leq1-\left(1-\frac{12}{\sqrt{k}}\right)r\leq\frac{12}{\sqrt{k}}+\frac{30}{k}\leq\frac{13}{\sqrt{k}}.
\]
Summing over $J\in\{P,Q,R\}$ and using $|e^{\ii x}-e^{\ii y}|\leq|x-y|$ for $x,y\in\mathbb{R}$, we conclude by the Cauchy--Schwarz inequality that $\bigl|\Phi(u)-\E(e^{\ii u\cdot F(\xi)})\bigr|\leq\|u\|\bigl(39/\sqrt{k}\bigr)^{1/2}\leq7\|u\|k^{-1/4}$.
\end{proof}

In the rest of this section, write $F=F(\xi)$ and $F_J=F_J(\xi)$. Recall that $f_{a_J}(\xi)=f_{a_J}(z)$. For $x\in V$ and $J\in\{P,Q,R\}$, let
\begin{equation}\label{eq:derivative}
\partial_xF_J=\frac{1}{\sigma_J}\sum_{A\ni x}a_J(A)z_{A\setminus\{x\}},
\end{equation}
where $A$ runs over the $h_J$-subsets containing $x$, and let $\partial_xF=(\partial_xF_P,\partial_xF_Q,\partial_xF_R)$. Note that $\partial_xF$ is independent of $\xi_x$, and is the change in $F$ when $\xi_x$ changes from $0$ to $1$ and the other $\xi_y$ are fixed. For $I,J\in\{P,Q,R\}$, let
\[
C_{IJ}=\frac{s}{h_I}\sum_{x\in V}\partial_xF_I\,\partial_xF_J,
\]
and let $\delta_{IJ}$ be $1$ if $I=J$ and $0$ otherwise.

\begin{lemma}\label{lem:stein}
For every $u\in\mathbb{R}^3$, we have
\[
\bigl|\E(e^{\ii u\cdot F})-e^{-\|u\|^2/2}\bigr|\leq\sum_{I,J\in\{P,Q,R\}}|u_Iu_J|\,\E|C_{IJ}-\delta_{IJ}|+\|u\|^3s\sum_{x\in V}\E\bigl(\|\partial_xF\|^3\bigr).
\]
\end{lemma}

\begin{proof}
For $t\in[0,1]$, let $g=e^{\ii tu\cdot F}$ and $\psi(t)=\E(g)$. For $x\in V$, let $g_x^+$ and $g_x^-$ be the values of $g$ when $\xi_x$ is replaced by $1$ and $0$, respectively. Averaging over $\xi_x$ alone, we see that $z_xg$ has mean $\rho(1-\rho)g_x^+-(1-\rho)\rho g_x^-=s(g_x^+-g_x^-)$. Since $\sum_{x\in V}z_x\partial_xF_I=h_IF_I$ by~\eqref{eq:derivative}, it follows that
\begin{equation}\label{eq:parts}
\E(F_Ig)=\frac{1}{h_I}\sum_{x\in V}\E(z_x\partial_xF_I\,g)=\frac{s}{h_I}\sum_{x\in V}\E\bigl(\partial_xF_I(g_x^+-g_x^-)\bigr).
\end{equation}
Let $y=tu\cdot\partial_xF$. Then $g_x^+=g_x^-e^{\ii y}$, and $g$ is one of $g_x^+$ and $g_x^-$. As $|e^{\pm\ii y}-1\mp\ii y|\leq y^2/2$, we obtain $|g_x^+-g_x^--\ii yg|\leq y^2/2$ in both cases. Hence~\eqref{eq:parts} leads to
\[
\psi'(t)=\ii\sum_{I\in\{P,Q,R\}}u_I\E(F_Ig)=-t\sum_{I,J\in\{P,Q,R\}}u_Iu_J\E(C_{IJ}g)+\varepsilon(t),
\]
where $|\varepsilon(t)|\leq\|u\|^3s\sum_{x\in V}\E(\|\partial_xF\|^3)$. Therefore, $|\psi'(t)+t\|u\|^2\psi(t)|$ is at most the right-hand side of the inequality in the lemma. Integrating the derivative $e^{t^2\|u\|^2/2}(\psi'(t)+t\|u\|^2\psi(t))$ of $e^{t^2\|u\|^2/2}\psi(t)$ from $0$ to $1$, and multiplying by $e^{-\|u\|^2/2}$, we obtain the required bound for $|\psi(1)-e^{-\|u\|^2/2}|$.
\end{proof}

To bound the right-hand side in Lemma~\ref{lem:stein}, we expand second moments of $C_{IJ}$ and fourth moments of $\partial_xF_J$ into sums over quadruples of subsets. For $I,J\in\{P,Q,R\}$, let $\mathcal{Q}_{IJ}$ be the set of quadruples $(A_1,A_2,A_3,A_4)$, where $A_1$ and $A_3$ are $h_I$-subsets and $A_2$ and $A_4$ are $h_J$-subsets of $V$, such that $A_1\cap A_2$, $A_3\cap A_4$ and $(A_1\cup A_2)\cap(A_3\cup A_4)$ are nonempty, and every point in $A_1\cup A_2\cup A_3\cup A_4$ lies in at least two of $A_1,A_2,A_3,A_4$.

\begin{lemma}\label{lem:quadruples}
For all $I,J\in\{P,Q,R\}$, we have
\[
\sum_{(A_1,A_2,A_3,A_4)\in\mathcal{Q}_{IJ}}\rho^{|A_1\cup A_2\cup A_3\cup A_4|}\,|a_I(A_1)a_J(A_2)a_I(A_3)a_J(A_4)|\leq2^{85}\sigma_I^2\sigma_J^2v^{-\frac{1}{4}}.
\]
\end{lemma}

\begin{proof}
Interchanging $A_1$ with $A_2$ and $A_3$ with $A_4$, we may assume that $(\beta_I-1)/(h_I-1)\leq(\beta_J-1)/(h_J-1)$. For $(A_1,A_2,A_3,A_4)\in\mathcal{Q}_{IJ}$, at least one of $A_3$ and $A_4$ meets $A_1\cup A_2$. Let $A$ be such a set, let $A'$ be the other one, and let $J'\in\{I,J\}$ be such that $A$ is an $h_{J'}$-subset. Let $t=|A_2\setminus A_1|$ and $t'=|A\setminus(A_1\cup A_2)|$. Then $t<h_J$ and $t'<h_{J'}$. Every point of $A'$ lies in $A_1\cup A_2\cup A$, and so the union of the four subsets has size $h_I+t+t'$. Since each point in the union lies in at least two of the four subsets, $2(h_I+t+t')\leq2h_I+2h_J$, that is, $t+t'\leq h_J$. In particular, the union has size at most $12$.

We choose $A_1$, $A_2$, $A$ and $A'$ successively. Given the previous subsets, there are at most $2^{12}$ choices for the intersection of the next subset with their union. Given this intersection, Lemma~\ref{lem:functions}\ref{item:completion} bounds the sum of $|a_J(A_2)|$ by $16v^{e_J(t)}$ and the sum of $|a_{J'}(A)|$ by $16v^{e_{J'}(t')}$, while $A'$ is determined and its contribution is at most $1$. Since the sum of $|a_I(A_1)|$ is at most $16v^{\beta_I}$ and there are two choices for $A$ among $A_3$ and $A_4$, the left-hand side of the inequality in the lemma is at most the maximum of
\[
2\cdot2^{36}\cdot16^3v^{\beta_I+e_J(t)+e_{J'}(t')}\rho^{h_I+t+t'}\leq2^{85}\sigma_I^2\sigma_J^2v^{e_J(t)+e_{J'}(t')-\beta_J}\rho^{t+t'-h_J}
\]
over all possible $t$ and $t'$, where the inequality follows from~\eqref{eq:sigma}. As $\rho\geq v^{-5/8}$, it suffices to prove that
\begin{equation}\label{eq:exponent}
e_J(t)+e_{J'}(t')-\beta_J+\frac{5}{8}(h_J-t-t')\leq-\frac{1}{4}.
\end{equation}
By~\eqref{eq:slope-proper} and our assumption on $I$ and $J$, we have $e_J(t)+e_{J'}(t')\leq(\beta_J-1)(t+t')/(h_J-1)$. If $t+t'=h_J$, then this upper bound is less than $\beta_J$, as $\beta_J<h_J$, and hence the left-hand side of~\eqref{eq:exponent} is at most $-1$. If $t+t'\leq h_J-1$, then the left-hand side of~\eqref{eq:exponent} is bounded above by a linear function of $t+t'$ whose values at $0$ and $h_J-1$ are $5h_J/8-\beta_J$ and $-3/8$, respectively. Since $5h_J/8-\beta_J\leq-1/4$, this proves~\eqref{eq:exponent}.
\end{proof}

\begin{lemma}\label{lem:moments}
For all $I,J\in\{P,Q,R\}$, we have $\E|C_{IJ}-\delta_{IJ}|\leq2^{44}v^{-1/8}$. Moreover,
\[
s\sum_{x\in V}\E\bigl(\|\partial_xF\|^3\bigr)\leq2^{48}v^{-\frac{1}{8}}.
\]
\end{lemma}

\begin{proof}
Since $\E(z_Az_{A'})=0$ for distinct subsets $A$ and $A'$ of $V$, we derive from~\eqref{eq:derivative} and Lemma~\ref{lem:covariance} that $\E(C_{IJ})=\E(F_IF_J)$. Hence $\E(C_{IJ})$ is $1$ if $I=J$, and is $0$ if exactly one of $I$ and $J$ is $P$. By Lemma~\ref{lem:functions}\ref{item:norm}, we also have
\[
\E(C_{QR})=\E(C_{RQ})=\frac{\langle a_Q,a_R\rangle}{\|a_Q\|\,\|a_R\|}\leq\frac{6Q(V)}{v\sqrt{Q(V)R(V)}}=\frac{6}{v}\sqrt{\frac{15}{v-8}}<\frac{1}{v}.
\]
Thus $|\E(C_{IJ})-\delta_{IJ}|<1/v$ in all cases. By~\eqref{eq:derivative},
\[
C_{IJ}=\frac{s}{h_I\sigma_I\sigma_J}\sum_{A_1,A_2}a_I(A_1)a_J(A_2)\sum_{x\in A_1\cap A_2}z_{A_1\setminus\{x\}}z_{A_2\setminus\{x\}},
\]
and so $\Var(C_{IJ})$ is the sum of
\[
\frac{s^2}{h_I^2\sigma_I^2\sigma_J^2}\,a_I(A_1)a_J(A_2)a_I(A_3)a_J(A_4)\,\Cov\bigl(z_{A_1\setminus\{x\}}z_{A_2\setminus\{x\}},\,z_{A_3\setminus\{y\}}z_{A_4\setminus\{y\}}\bigr)
\]
over all $A_1,A_2,A_3,A_4$, $x\in A_1\cap A_2$ and $y\in A_3\cap A_4$. The covariance is zero by independence if $A_1\cup A_2$ and $A_3\cup A_4$ are disjoint. It is also zero if some point $w$ lies in exactly one of the four subsets, since then $w\notin\{x,y\}$ and $\E(z_w)=0$. Hence only the quadruples in $\mathcal{Q}_{IJ}$ contribute. For such a quadruple, let $\ell=|A_1\cup A_2\cup A_3\cup A_4|$. Write the covariance as $\E(z_{A_1\setminus\{x\}}z_{A_2\setminus\{x\}}z_{A_3\setminus\{y\}}z_{A_4\setminus\{y\}})$ minus the product of two expectations. Since $|z_w|\leq1$ and $\E(z_w^2)=s\leq\rho$ for every $w\in V$, each point of the union other than $x$ and $y$ contributes a factor of absolute value at most $\rho$ to each of these two terms. As $s^2\leq\rho^{|\{x,y\}|}$, it follows that the product of $s^2$ and the absolute value of the covariance is at most $2\rho^\ell$. There are at most $h_I^2$ choices for $(x,y)$, and so Lemma~\ref{lem:quadruples} gives $\Var(C_{IJ})\leq2^{86}v^{-1/4}$. Therefore, $\E|C_{IJ}-\delta_{IJ}|\leq2^{43}v^{-1/8}+v^{-1}\leq2^{44}v^{-1/8}$.

Next, we expand $(\partial_xF_J)^4$ by~\eqref{eq:derivative} into a sum over quadruples of $h_J$-subsets containing $x$. By independence, only the quadruples in $\mathcal{Q}_{JJ}$ have nonzero contribution to the expectation, and if the union of the four subsets has size $\ell$, then the expectation of the corresponding product has absolute value at most $\rho^{\ell-1}$. Since each quadruple occurs for at most $h_J$ points $x$, we deduce from Lemma~\ref{lem:quadruples} that
\[
s\sum_{x\in V}\E\bigl((\partial_xF_J)^4\bigr)\leq2^{85}h_Jv^{-\frac{1}{4}}.
\]
Since $\|\partial_xF\|^4\leq3\sum_J(\partial_xF_J)^4$ and $h_P+h_Q+h_R=16$, this gives $s\sum_{x\in V}\E(\|\partial_xF\|^4)\leq2^{91}v^{-1/4}$. Moreover, $s\sum_{x\in V}\E(\|\partial_xF\|^2)=\sum_Jh_J\E(C_{JJ})=16$. By the Cauchy--Schwarz inequality,
\[
s\sum_{x\in V}\E\bigl(\|\partial_xF\|^3\bigr)\leq\bigl(16\cdot2^{91}v^{-\frac{1}{4}}\bigr)^{\frac{1}{2}}\leq2^{48}v^{-\frac{1}{8}}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:central}
For every $u\in\mathcal{U}$, we have $|\Phi(u)-e^{-\|u\|^2/2}|\leq\tau^{-7}$.
\end{proposition}

\begin{proof}
Let $u\in\mathcal{U}$. Then $\|u\|\leq2\tau^4$. Note that $v^{-1/8}=\tau^{-20}$ and $k^{-1/4}\leq v^{-3/32}=\tau^{-15}$. By Lemmas~\ref{lem:stein} and~\ref{lem:moments}, we have
\[
\bigl|\E(e^{\ii u\cdot F(\xi)})-e^{-\|u\|^2/2}\bigr|\leq\bigl(3\|u\|^2\cdot2^{44}+\|u\|^3\cdot2^{48}\bigr)\tau^{-20}\leq2^{52}\tau^{-8}.
\]
Combining this with Lemma~\ref{lem:replacement}, we obtain $|\Phi(u)-e^{-\|u\|^2/2}|\leq14\tau^{-11}+2^{52}\tau^{-8}\leq\tau^{-7}$.
\end{proof}

\section{The integrand away from the origin}\label{sec:outer}

In this section we bound $|\Phi(u)|$ for $u\in\mathcal{L}\setminus\mathcal{U}$. The idea is to find many copies of a small configuration in $V$ on pairwise disjoint sets of points, and to use the independence of the random variables $\xi_x$.

\subsection{Disjoint copies of configurations}

For $J\in\{P,Q,R\}$, let $\mathcal{C}_J$ be the subspace of $\mathbb{F}_2^{h_J}$ given by
\[
\mathcal{C}_P=\langle(1,1,1,1)\rangle,\quad\mathcal{C}_Q=\langle(1,1,1,1,0,0),(1,1,0,0,1,1)\rangle,\quad\mathcal{C}_R=\langle(1,1,1,1,1,1)\rangle.
\]
For a vector space $W$ over $\mathbb{F}_2$, let
\[
\Lambda_J(W)=\biggl\{(w_1,\ldots,w_{h_J})\in W^{h_J}\,\biggm|\,\sum_{i=1}^{h_J}a_iw_i=0\text{ for all }(a_1,\ldots,a_{h_J})\in\mathcal{C}_J\biggr\}.
\]
As $h_J-\dim(\mathcal{C}_J)=\beta_J$, we have $|\Lambda_J(W)|=|W|^{\beta_J}$. Let $I$ be a subset of $\{1,\ldots,h_J\}$ of size $t$. The projection of $\mathcal{C}_J$ to the coordinates indexed by $I$ has dimension at least $t-e_J(t)$, as one checks directly from the definitions. Hence there is a subset $I'$ of $I$ of size at most $e_J(t)$ with the following property:
\begin{equation}\label{eq:determine}
\begin{aligned}
&\text{every element of $\Lambda_J(W)$ whose coordinates outside $I$ are all zero}\\
&\text{is determined by its coordinates indexed by $I'$.}
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:packing}
Let $J\in\{P,Q,R\}$, let $h=h_J$ and $\beta=\beta_J$, and let $U$ and $W$ be vector spaces over $\mathbb{F}_2$ of orders $m$ and $n$, respectively, such that $2^{\beta-1}m^\beta n\leq v$. There exist injections $\iota_1,\ldots,\iota_h$ from $U\times W$ to $V$ with pairwise disjoint images such that the following statements hold for all $p_1,\ldots,p_h\in U$ and $w_1,\ldots,w_h\in W$, where $S=\{\iota_i(p_i,w_i)\mid i\in\{1,\ldots,h\}\}$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{item:copies} The set $S$ has type $J$ if and only if $p_1=\cdots=p_h$ and $(w_1,\ldots,w_h)\in\Lambda_J(W)$.
\item\label{item:no-other} If $J=Q$, then $S$ does not have type $R$. If $J=R$, then $S$ does not have type $Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the definition of $\mathcal{C}_J$ and Table~\ref{tab:types}, there are distinct points $b_1,\ldots,b_h\in\mathbb{F}_2^{\beta-1}$ such that
\[
\mathcal{C}_J=\biggl\{(a_1,\ldots,a_h)\in\mathbb{F}_2^h\,\biggm|\,\sum_{i=1}^ha_i=0,\ \sum_{i=1}^ha_ib_i=0\biggr\}.
\]
Write $b_i=(b_{i,1},\ldots,b_{i,\beta-1})$. Since $2^{\beta-1}m^\beta n\leq v$, we may identify $\mathbb{F}_2^{\beta-1}\oplus U^\beta\oplus W$ with a subspace of $V$. For $i\in\{1,\ldots,h\}$, let
\[
\iota_i(p,w)=\bigl(b_i,(p,b_{i,1}p,\ldots,b_{i,\beta-1}p),w\bigr)\quad\text{for }p\in U\text{ and }w\in W.
\]
Since $b_1,\ldots,b_h$ are distinct, the images of $\iota_1,\ldots,\iota_h$ are pairwise disjoint.

Let $x_i=\iota_i(p_i,w_i)$ for $i\in\{1,\ldots,h\}$, and let $\mathcal{C}$ be the set of $(a_1,\ldots,a_h)\in\mathbb{F}_2^h$ with $\sum_ia_i=0$ and $\sum_ia_ix_i=0$. Considering the first component of each $x_i$, we see that $\mathcal{C}\subseteq\mathcal{C}_J$. Thus $S$ has type $J$ if and only if $\mathcal{C}=\mathcal{C}_J$. Moreover, $\mathcal{C}_Q$ does not contain $(1,1,1,1,1,1)$, and $\mathcal{C}_R$ has no element with exactly four nonzero coordinates. This proves~\ref{item:no-other}.

If $p_1=\cdots=p_h$ and $(w_1,\ldots,w_h)\in\Lambda_J(W)$, then clearly $\mathcal{C}=\mathcal{C}_J$. Conversely, suppose that $\mathcal{C}=\mathcal{C}_J$. Then $(w_1,\ldots,w_h)\in\Lambda_J(W)$. Let $(a_1,\ldots,a_h)$ be a nonzero element of $\mathcal{C}_J$, and let $I=\{i\mid a_i=1\}$. By the definition of $\mathcal{C}_J$, no nonzero element of $\mathcal{C}_J$ has all its nonzero coordinates indexed by a proper subset of $I$. Let $\pi\colon U\to\mathbb{F}_2$ be a linear function. Applying $\pi$ to the coordinates of $\sum_ia_ix_i=0$ in $U^\beta$ gives $\sum_{i\in I}\pi(p_i)=0$ and $\sum_{i\in I}\pi(p_i)b_i=0$. Hence the vector whose $i$-th coordinate is $\pi(p_i)$ for $i\in I$ and $0$ for $i\notin I$ lies in $\mathcal{C}_J$, and so it is either $0$ or $(a_1,\ldots,a_h)$. This means that $\pi(p_i)$ is the same for all $i\in I$. As $\pi$ is arbitrary, $p_i$ is the same for all $i\in I$. If $J\in\{P,R\}$, then $I=\{1,\ldots,h\}$. If $J=Q$, then the sets $I$ for the three nonzero elements of $\mathcal{C}_Q$ pairwise intersect, and their union is $\{1,\ldots,6\}$. Therefore, $p_1=\cdots=p_h$ in all cases.
\end{proof}

Let $\omega=2s$. Then $\omega\leq1/2$. For $J\in\{P,Q,R\}$ and a vector space $W$ over $\mathbb{F}_2$ of order $n$, let $\zeta_i(w)$ with $i\in\{1,\ldots,h_J\}$ and $w\in W$ be independent random variables taking the values $1$, $-1$ and $0$ with probabilities $\omega/2$, $\omega/2$ and $1-\omega$, respectively. Let
\begin{equation}\label{eq:Z}
Z_{J,n}=\sum_{(w_1,\ldots,w_{h_J})\in\Lambda_J(W)}\ \prod_{i=1}^{h_J}\zeta_i(w_i)\quad\text{and}\quad\varphi_{J,n}(\theta)=\E(e^{\ii\theta Z_{J,n}})\quad\text{for }\theta\in\mathbb{R}.
\end{equation}
Since $Z_{J,n}$ is a linear combination of the variables $\zeta_{h_J}(w)$ when the other variables are fixed, $\varphi_{J,n}(\theta)$ is the expectation of a product of factors of the form $1-\omega+\omega\cos(y)$. Hence $0\leq\varphi_{J,n}(\theta)\leq1$.

\begin{lemma}\label{lem:fourth}
Let $J\in\{P,Q,R\}$, let $h=h_J$, and let $\nu=n^{\beta_J}\omega^h$. Then $\E(Z_{J,n}^2)=\nu$ and $\E(Z_{J,n}^4)\leq\nu+4^h\max(\nu^{4/3},\nu^2)$.
\end{lemma}

\begin{proof}
Distinct elements of $\Lambda_J(W)$ give products in~\eqref{eq:Z} with zero covariance, and so $\E(Z_{J,n}^2)=\nu$. For the fourth moment, consider $w^{(j)}=(w_1^{(j)},\ldots,w_h^{(j)})\in\Lambda_J(W)$ for $j\in\{1,2,3,4\}$ such that the product of the variables $\zeta_i(w_i^{(j)})$ over all $i$ and $j$ has nonzero expectation. Then, for each $i\in\{1,\ldots,h\}$, either $w_i^{(1)},\ldots,w_i^{(4)}$ are all equal, contributing a factor $\omega$ to the expectation, or they form two pairs of equal entries with distinct values, contributing a factor $\omega^2$. Let $I$ be the set of indices $i$ of the second kind, and let $t=|I|$. The case $I=\varnothing$ contributes $n^{\beta_J}\omega^h=\nu$ in total.

Suppose that $I\neq\varnothing$, and fix $I$ and the pairing of the four entries for each $i\in I$. There are at most $4^h$ choices for these data. Given $w^{(1)}$, the coordinates of $w^{(j)}-w^{(1)}\in\Lambda_J(W)$ outside $I$ are zero for all $j\in\{2,3,4\}$. Let $I'$ be as in~\eqref{eq:determine}. For each $i\in I'$, the three elements $w_i^{(j)}-w_i^{(1)}$ with $j\in\{2,3,4\}$ are determined by the pairing and a single element of $W$. Hence there are at most $n^{|I'|}\leq n^{e_J(t)}$ choices for $(w^{(2)},w^{(3)},w^{(4)})$. Since $I\neq\varnothing$, this also shows that $I'\neq\varnothing$, and so $t\geq2$ as $e_J(1)=0$. Thus the total contribution for the given data is at most
\[
n^{\beta_J+e_J(t)}\omega^{(h-t)+2t}=\nu^{1+\frac{t}{h}}n^{e_J(t)-\frac{\beta_Jt}{h}}\leq\nu^{1+\frac{t}{h}}\leq\max\bigl(\nu^{\frac{4}{3}},\nu^2\bigr),
\]
where the first inequality follows from~\eqref{eq:slope} and the second from $1/3\leq t/h\leq1$.
\end{proof}

\begin{lemma}\label{lem:block}
Let $J\in\{P,Q,R\}$, let $h=h_J$ and $\beta=\beta_J$, and let $\theta\in\mathbb{R}$ with $0<|\theta|\leq\pi$. Let $n$ be the largest power of $2$ such that $n^\beta\leq\max(1,2^{-60}\theta^{-2}\omega^{-h})$. Then $\varphi_{J,n}(\theta)\leq1-2^{-70}$.
\end{lemma}

\begin{proof}
Let $\nu=n^\beta\omega^h$. Then $\theta^2\nu>2^{-60-\beta}\geq2^{-65}$ by the maximality of $n$. We first show that $\theta^2\E(Z_{J,n}^4)\leq11\nu$. If $n=1$, then $Z_{J,1}\in\{-1,0,1\}$, and so $\theta^2\E(Z_{J,1}^4)=\theta^2\nu\leq\pi^2\nu<11\nu$. If $n>1$, then $\theta^2\nu\leq2^{-60}$, and Lemma~\ref{lem:fourth} gives
\[
\frac{\theta^2\E(Z_{J,n}^4)}{\nu}\leq\theta^2+4^h\max\bigl(|\theta|^{\frac{4}{3}}(\theta^2\nu)^{\frac{1}{3}},\theta^2\nu\bigr)\leq\pi^2+2^{12}\cdot2^3\cdot2^{-20}<11.
\]
Since $\cos(y)\leq1-y^2/2+y^4/24$ for all $y\in\mathbb{R}$, we conclude that
\[
\varphi_{J,n}(\theta)\leq1-\frac{\theta^2\nu}{2}+\frac{\theta^4\E(Z_{J,n}^4)}{24}\leq1-\frac{\theta^2\nu}{24}\leq1-2^{-70}.\qedhere
\]
\end{proof}

For $u\in\mathcal{L}$ and $J\in\{P,Q,R\}$, let $\theta_J=u_J/\sigma_J$, so that $|\theta_J|\leq\pi$. Let $\tau_P=\tau^4$ and $\tau_Q=\tau_R=\tau$.

\begin{lemma}\label{lem:sizes}
Let $u\in\mathcal{L}$ and $J\in\{P,Q,R\}$ with $|u_J|\geq\tau_J$, let $\beta=\beta_J$, let $n$ be as in Lemma~\ref{lem:block} with $\theta=\theta_J$, and let $m$ be the largest power of $2$ such that $2^{\beta-1}m^\beta n\leq v$. Then $m\geq\tau_J^{2/\beta^2}>2^{130}$ and $\varphi_{J,n}(\theta_J)^{m/128}\leq v^{-2^{20}}$.
\end{lemma}

\begin{proof}
By~\eqref{eq:sigma} and~\eqref{eq:total}, we have $\sigma_J^2\leq\omega^{h_J}v^\beta$. Hence $\theta_J^{-2}\omega^{-h_J}\leq v^\beta/\tau_J^2$, and so $n^\beta\leq2^{-60}v^\beta/\tau_J^2$. In particular, $2^{\beta-1}n\leq v$, and so $m$ exists. By the maximality of $m$,
\[
m^\beta>\frac{v}{2^{2\beta-1}n}\geq2^{\frac{60}{\beta}-2\beta+1}\tau_J^{\frac{2}{\beta}}\geq\tau_J^{\frac{2}{\beta}}.
\]
Since $\tau_P^{2/9}=\tau^{8/9}$, $\tau_Q^{2/16}=\tau^{1/8}$ and $\tau_R^{2/25}=\tau^{2/25}$, we have $m\geq\tau^{2/25}=2^{d/2000}>2^{130}$. Lemma~\ref{lem:block} implies that $\varphi_{J,n}(\theta_J)^{m/128}\leq e^{-2^{-77}m}$, where $2^{-77}m\geq2^{d/2000-77}\geq2^{20}d$ as $d\geq2^{18}$. This completes the proof.
\end{proof}

\subsection{Taking differences}

Let $\xi'=(\xi'_x)_{x\in V}$ be an independent copy of $\xi$. Let $A_1,\ldots,A_h$ be pairwise disjoint subsets of $V$, where $h\geq2$. For $I\subseteq\{1,\ldots,h\}$, let $\xi^I$ be the random subset of $V$ that agrees with $\xi'$ on $\bigcup_{i\in I}A_i$ and with $\xi$ elsewhere. For a real-valued function $g$ on the set of subsets of $V$, let
\[
\mathcal{D}g=\sum_{I\subseteq\{1,\ldots,h\}}(-1)^{|I|}g(\xi^I).
\]

\begin{lemma}\label{lem:difference}
With the above notation, the following statements hold:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{item:monomial} Let $A\subseteq V$, and for $B\subseteq V$, let $g(B)$ be $1$ if $A\subseteq B$ and $0$ otherwise. If $A\cap A_i=\varnothing$ for some $i\in\{1,\ldots,h\}$, then $\mathcal{D}g=0$. If $A$ consists of exactly one point $x_i$ from each $A_i$, then $\mathcal{D}g=\prod_{i=1}^h(\xi_{x_i}-\xi'_{x_i})$.
\item\label{item:box} Let $u\in\mathbb{R}^3$, and let $g$ be a real-valued function on the set of subsets of $V$. If $g(B)=u\cdot F(B)$ for every $k$-subset $B$ of $V$, then $\E(e^{\ii\mathcal{D}g})$ is a nonnegative real number, and $|\Phi(u)|\leq(v+1)\E(e^{\ii\mathcal{D}g})^{1/2^h}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $A\cap A_i=\varnothing$, then the terms in $\mathcal{D}g$ for $I$ and $I\cup\{i\}$ with $i\notin I$ cancel. If $A=\{x_1,\ldots,x_h\}$ with $x_i\in A_i$, then expanding $\prod_{i=1}^h(\xi_{x_i}-\xi'_{x_i})$ gives $\mathcal{D}g$. This proves~\ref{item:monomial}.

To prove~\ref{item:box}, we first note that
\begin{equation}\label{eq:box}
|\E(e^{\ii g(\xi)})|^{2^h}\leq\E(e^{\ii\mathcal{D}g}),
\end{equation}
where the right-hand side is real and nonnegative. In fact, taking the conditional expectation over the variables indexed by $A_1$ and applying the Cauchy--Schwarz inequality, we obtain $|\E(e^{\ii g(\xi)})|^2\leq\E(e^{\ii(g(\xi)-g(\xi^{\{1\}}))})$. Repeating this with $A_2,\ldots,A_h$ in turn gives~\eqref{eq:box}. For $\gamma\in\mathbb{R}$, let $g_\gamma(B)=g(B)+\gamma(|B|-k)$. Since $h\geq2$, it follows from~\ref{item:monomial} that $\mathcal{D}g_\gamma=\mathcal{D}g$. Given $|\xi|=k$, the random subset $\xi$ has the same distribution as $B_k$, and so
\[
\Prob(|\xi|=k)\Phi(u)=\frac{1}{2\pi}\int_{-\pi}^{\pi}\E(e^{\ii g_\gamma(\xi)})\,d\gamma.
\]
By~\eqref{eq:box} applied to $g_\gamma$, the absolute value of the right-hand side is at most $\E(e^{\ii\mathcal{D}g})^{1/2^h}$. Since $k$ is the most likely value of the binomial variable $|\xi|$, we have $\Prob(|\xi|=k)\geq1/(v+1)$, and the conclusion follows.
\end{proof}

\begin{lemma}\label{lem:six}
Let $u\in\mathcal{L}$. If $|u_Q|\geq\tau$ or $|u_R|\geq\tau$, then $|\Phi(u)|\leq v^{-10}$.
\end{lemma}

\begin{proof}
Let $J\in\{Q,R\}$ with $|u_J|\geq\tau$, and let $n$ and $m$ be as in Lemma~\ref{lem:sizes}. Let $A_1,\ldots,A_6$ be the images of the injections $\iota_1,\ldots,\iota_6$ in Lemma~\ref{lem:packing}. For $B\subseteq V$, let
\[
g(B)=(\theta_P-3c\theta_Q+c\theta_R)(P(B)-\mu_P)+\theta_Q(Q(B)-\mu_Q)+\theta_R(R(B)-\mu_R).
\]
Then $g(B)=u\cdot F(B)$ for every $k$-subset $B$ of $V$ by~\eqref{eq:fP}, \eqref{eq:fQ} and~\eqref{eq:fR}. We apply Lemma~\ref{lem:difference}\ref{item:monomial} to each term of $g$. Constants and affine planes do not contribute to $\mathcal{D}g$. A $6$-subset contributes only if it consists of one point from each $A_i$, and by Lemma~\ref{lem:packing} such a subset of type $Q$ or $R$ has type $J$ and is of the form $\{\iota_1(p,w_1),\ldots,\iota_6(p,w_6)\}$ with $p\in U$ and $(w_1,\ldots,w_6)\in\Lambda_J(W)$. Hence $\mathcal{D}g=\theta_J\sum_{p\in U}Z^{(p)}$, where
\begin{equation}\label{eq:Zp}
Z^{(p)}=\sum_{(w_1,\ldots,w_6)\in\Lambda_J(W)}\ \prod_{i=1}^6\bigl(\xi_{\iota_i(p,w_i)}-\xi'_{\iota_i(p,w_i)}\bigr).
\end{equation}
The differences $\xi_x-\xi'_x$ are independent and take the values $1$, $-1$ and $0$ with probabilities $\omega/2$, $\omega/2$ and $1-\omega$, respectively. Thus $Z^{(p)}$ for $p\in U$ are independent copies of $Z_{J,n}$, and so $\E(e^{\ii\mathcal{D}g})=\varphi_{J,n}(\theta_J)^m$. By Lemmas~\ref{lem:difference}\ref{item:box} and~\ref{lem:sizes}, we conclude that $|\Phi(u)|\leq(v+1)\varphi_{J,n}(\theta_J)^{m/64}\leq v^{-10}$.
\end{proof}

It remains to consider $u\in\mathcal{L}$ with $|u_P|\geq\tau^4$, $|u_Q|\leq\tau$ and $|u_R|\leq\tau$. For such $u$, let $n$ and $m$ be as in Lemma~\ref{lem:sizes} with $J=P$, and let $A_1,\ldots,A_4$ be the images of the injections $\iota_1,\ldots,\iota_4$ in Lemma~\ref{lem:packing} with $J=P$. Then $4m^3n\leq v<32m^3n$ and $m\geq\tau^{8/9}$. Since $|A_i|=mn$ for $i\in\{1,2,3,4\}$, it follows that
\begin{equation}\label{eq:group-size}
\frac{|A_i|}{v}\leq\frac{1}{4m^2}\leq\frac{1}{4}\tau^{-\frac{16}{9}}.
\end{equation}
Some $6$-subsets of $V$ now meet all of $A_1,\ldots,A_4$, and we bound their contribution as follows.

\begin{lemma}\label{lem:remainder}
With the above notation, let $q=2^{15}$ and $Y=\mathcal{D}(\theta_Qf_{a_Q}+\theta_Rf_{a_R})$. Then $\E(|Y|^q)\leq v^{-200}$.
\end{lemma}

\begin{proof}
Let $\mathcal{S}$ be the set of $6$-subsets of $V$ meeting all of $A_1,\ldots,A_4$. Let $J\in\{Q,R\}$ and $\beta=\beta_J$. We first show that, for every $(6-t)$-subset $T$ of $V$ with $t\in\{0,\ldots,6\}$,
\begin{equation}\label{eq:restricted}
\sum_{S\in\mathcal{S},\,S\supseteq T}|a_J(S)|\leq16\left(\frac{v^{\beta/6}}{\tau}\right)^t.
\end{equation}
For $t\leq5$, this follows from Lemma~\ref{lem:functions}\ref{item:completion}, since~\eqref{eq:slope-proper} gives $e_J(t)\leq(\beta-1)t/5\leq\beta t/6-t/30$. Now let $t=6$. Every $S\in\mathcal{S}$ contains a $4$-subset consisting of one point from each $A_i$. There are $(mn)^4$ such $4$-subsets, and exactly $mn^3$ of them are affine planes by Lemma~\ref{lem:packing}, where $mn^3=(mn)^4/(m^3n)<32(mn)^4/v$. Summing the bounds in Lemma~\ref{lem:functions}\ref{item:four} over these $4$-subsets and using~\eqref{eq:group-size}, we obtain
\[
\sum_{S\in\mathcal{S}}|a_Q(S)|\leq(96+44)(mn)^4\leq v^4\tau^{-\frac{64}{9}}\quad\text{and}\quad\sum_{S\in\mathcal{S}}|a_R(S)|\leq2v(mn)^4\leq v^5\tau^{-\frac{64}{9}}.
\]
This proves~\eqref{eq:restricted}.

Let $f_{J,\mathcal{S}}(z)=\theta_J\sum_{S\in\mathcal{S}}a_J(S)z_S$. Expanding $f_{J,\mathcal{S}}(z)^q$, we see that $\E(f_{J,\mathcal{S}}(z)^q)$ is at most the sum of
\[
|\theta_J|^q\rho^{|S_1\cup\cdots\cup S_q|}\,|a_J(S_1)\cdots a_J(S_q)|
\]
over all $(S_1,\ldots,S_q)\in\mathcal{S}^q$ such that every point of the union lies in at least two of $S_1,\ldots,S_q$. For such a $q$-tuple, let $\ell=|S_1\cup\cdots\cup S_q|$. Then $\ell\leq3q$. We choose $S_1,\ldots,S_q$ successively. Given $S_1,\ldots,S_{j-1}$, there are at most $(6q+1)^6<2^{108}$ choices for the intersection of $S_j$ with their union, and given this intersection, the sum of $|a_J(S_j)|$ is bounded by~\eqref{eq:restricted} with $t=|S_j\setminus(S_1\cup\cdots\cup S_{j-1})|$. Since these numbers $t$ sum to $\ell$, it follows that
\[
\E\bigl(f_{J,\mathcal{S}}(z)^q\bigr)\leq\bigl(2^{108}\cdot16|\theta_J|\bigr)^q\max_{0\leq\ell\leq3q}\left(\frac{\rho v^{\beta/6}}{\tau}\right)^\ell=\bigl(2^{112}|\theta_J|\rho^3v^{\frac{\beta}{2}}\tau^{-3}\bigr)^q\leq\bigl(2^{121}\tau^{-2}\bigr)^q,
\]
where the equality holds as $\rho v^{\beta/6}\geq v^{-5/8+2/3}>\tau$, and the last inequality holds as $|\theta_J|\leq\tau/\sigma_J\leq2^9\tau\rho^{-3}v^{-\beta/2}$ by~\eqref{eq:sigma}.

For $I\subseteq\{1,2,3,4\}$, let $z^I=\xi^I-\rho\mathbf{1}$. By~\eqref{eq:shift}, we have $f_{a_J}(\xi^I)=f_{a_J}(z^I)$. As in Lemma~\ref{lem:difference}\ref{item:monomial}, the terms of $f_{a_J}(z^I)$ indexed by the subsets $S\notin\mathcal{S}$ cancel in $\mathcal{D}f_{a_J}$, and hence
\begin{equation}\label{eq:Y}
Y=\sum_{I\subseteq\{1,2,3,4\}}(-1)^{|I|}\bigl(f_{Q,\mathcal{S}}(z^I)+f_{R,\mathcal{S}}(z^I)\bigr).
\end{equation}
Since each $z^I$ has the same distribution as $z$, the Minkowski inequality gives $\E(|Y|^q)\leq(32\cdot2^{121}\tau^{-2})^q\leq\tau^{-q}\leq v^{-200}$.
\end{proof}

\begin{proposition}\label{prop:outer}
For every $u\in\mathcal{L}\setminus\mathcal{U}$, we have $|\Phi(u)|\leq v^{-10}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:six}, we may assume that $|u_P|\geq\tau^4$, $|u_Q|\leq\tau$ and $|u_R|\leq\tau$. Let $q$ and $Y$ be as in Lemma~\ref{lem:remainder}. For $B\subseteq V$, let $g(B)=\theta_P(P(B)-\mu_P)+\theta_Qf_{a_Q}(B)+\theta_Rf_{a_R}(B)$. Then $g(B)=u\cdot F(B)$ for every $k$-subset $B$ by~\eqref{eq:fP}. As in the proof of Lemma~\ref{lem:six}, we have $\mathcal{D}g=\theta_P\sum_{p\in U}Z^{(p)}+Y$, where $Z^{(p)}$ is defined as in~\eqref{eq:Zp} with $P$ and $4$ in place of $J$ and $6$, and $Z^{(p)}$ for $p\in U$ are independent copies of $Z_{P,n}$. By Taylor's formula,
\[
\bigl|\E(e^{\ii\mathcal{D}g})\bigr|\leq\sum_{j=0}^{q-1}\frac{1}{j!}\,\Bigl|\E\Bigl(Y^je^{\ii\theta_P\sum_{p\in U}Z^{(p)}}\Bigr)\Bigr|+\frac{\E(|Y|^q)}{q!}.
\]

Let $j\in\{0,\ldots,q-1\}$. By~\eqref{eq:Y}, $Y$ is a sum of at most $32\binom{v}{6}\leq v^6$ terms of the form $\pm\theta_Ja_J(S)z^I_S$ with $J\in\{Q,R\}$. Since $|\theta_J|\leq\tau/\sigma_J\leq1$ and $|a_J(S)|\leq1$, each of these terms has absolute value at most $1$. Hence $Y^j$ is a sum of at most $v^{6j}$ products of absolute value at most $1$, each of which depends only on $\xi_x$ and $\xi'_x$ for at most $6j$ points $x$. Let $y$ be such a product. For distinct $p\in U$, the variables $Z^{(p)}$ depend on disjoint sets of points. Hence there are at least $m-6j$ elements $p\in U$ such that $Z^{(p)}$ depends on none of the points on which $y$ depends. Fixing all $\xi_x$ and $\xi'_x$ except those on which these $Z^{(p)}$ depend, and averaging over the latter, we obtain
\[
\Bigl|\E\Bigl(ye^{\ii\theta_P\sum_{p\in U}Z^{(p)}}\Bigr)\Bigr|\leq\varphi_{P,n}(\theta_P)^{m-6j}\leq\varphi_{P,n}(\theta_P)^{\frac{m}{2}}\leq v^{-2^{20}},
\]
where the last two inequalities follow from $m>2^{130}>12q$ and Lemma~\ref{lem:sizes}.

Combining the above estimates with Lemma~\ref{lem:remainder}, we deduce that
\[
\E(e^{\ii\mathcal{D}g})\leq v^{6q}\cdot v^{-2^{20}}+v^{-200}\leq2v^{-200}.
\]
Therefore, $|\Phi(u)|\leq(v+1)(2v^{-200})^{1/16}\leq v^{-10}$ by Lemma~\ref{lem:difference}\ref{item:box}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:realization}
Let $d\geq2^{18}$ and $v^{3/8}\leq k\leq v/2$. If $\mu_P$, $\mu_Q$ and $\mu_R$ are integers, then there is a $k$-subset $B$ of $V$ such that $(P(B),Q(B),R(B))=(\mu_P,\mu_Q,\mu_R)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:inversion}, it suffices to show that the integral of $\Phi$ over $\mathcal{L}$ is nonzero. Recall that $\mathcal{U}$ has volume $8\tau^6$ and $\mathcal{L}$ has volume at most $v^6$. Since $[-1,1]^3\subseteq\mathcal{U}$, it follows from Propositions~\ref{prop:central} and~\ref{prop:outer} that the real part of this integral is at least
\[
\int_{[-1,1]^3}e^{-\|u\|^2/2}\,du-8\tau^6\cdot\tau^{-7}-v^6\cdot v^{-10}\geq8e^{-\frac{3}{2}}-8\tau^{-1}-v^{-4}>0.\qedhere
\]
\end{proof}

\begin{proof}[\rm\textbf{Proof of Theorem~\ref{thm:main}}]
Suppose that~\ref{item:design} holds. Then the block set of the design is $B^K$ for some block $B$ and some subgroup $K$ of $G=\AGL_d(2)$. By Lemma~\ref{lem:config}, the numbers $\mu_P$, $\mu_Q$ and $\mu_R$ are equal to $P(B)$, $Q(B)$ and $R(B)$, respectively, and hence are integers. Then Lemma~\ref{lem:integrality} gives~\ref{item:arithmetic}.

Conversely, suppose that~\ref{item:arithmetic} holds. By Lemma~\ref{lem:integrality}, condition~\ref{item:arithmetic} also holds with $v-k$ in place of $k$. Hence, by~\eqref{eq:complement}, we may assume that $k\leq v/2$. By Lemmas~\ref{lem:arith} and~\ref{lem:integrality}, we have $k>v^{3/8}$, and $\mu_P$, $\mu_Q$ and $\mu_R$ are integers. Thus Proposition~\ref{prop:realization} and Lemma~\ref{lem:config} yield a $k$-subset $B$ of $V$ such that $(V,B^G)$ is a $6$-design. Since $k>v^{3/8}=2^{3d/8}>d^2+d$, we have
\[
|B^G|\leq|G|=v\prod_{i=0}^{d-1}(v-2^i)<2^{d^2+d}<2^k\leq\left(\frac{v}{k}\right)^k\leq\binom{v}{k}.
\]
Hence $(V,B^G)$ is noncomplete. This proves~\ref{item:design} and the last statement of the theorem.
\end{proof}

\section*{AI disclosure}

AI tools, namely ChatGPT (OpenAI) and Claude (Anthropic), were used substantially in this work. The authors noticed that the divisibility conditions arising from the conjecture are very restrictive, and proposed to investigate the precise relation between these conditions and the conjecture, with a focus on the existence of the designs and with the probabilistic method as the main approach. Based on this input, the proofs were developed by AI tools, which were also used to largely draft the manuscript. The authors have partially checked the proofs and revised the manuscript, and are still working on further revisions.

\end{document}